\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=25mm,top=22mm,bottom=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{HTML}{143146}
\definecolor{link}{HTML}{115C60}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
  pdftitle={Torus actions and characteristic classes of flat odd sphere bundles},
  pdfauthor={Nuutti Kuosa},pdfsubject={Geometric topology}]{hyperref}
\newcommand{\Diff}{\operatorname{Diff}}
\newcommand{\Bun}{\operatorname{Bun}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\eps}{\varepsilon}
\newtheorem{mainresult}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\title{\bfseries\color{ink}Torus actions and characteristic classes\\
       of flat odd sphere bundles}
\author{Nuutti Kuosa}
\date{}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
The Euler class and the Pontryagin classes through $p_{n-1}$ are
algebraically independent in the rational and real cohomology of the identity
component of the smooth diffeomorphism group of $S^{2n-1}$, regarded as
a discrete group, for every $n\geq 2$. The same holds for the full
orientation-preserving group. This answers a question of Nariman and
extends Prigge's result for the $3$-sphere. We also prove injectivity
from $H^*(B\mathrm{SO}(2n);\RR)$ to the relative Gelfand--Fuks cohomology
of $S^{2n-1}$ for every $n\geq 2$, confirming an expectation of Prigge.
The first proof uses a Haefliger structure on bundles
associated to locally free circle actions. More generally, for a torus
acting on a closed connected oriented manifold of dimension at
least two, we determine, over both fields, the radical of the kernel
of the pullback along the Borel projection
for the space of Haefliger lifts. When the torus has a common fixed
point, the radical is the ideal of classes restricting to zero on the
identity component of the action kernel. In the absence of a common
fixed point, the pullback is injective.
\end{abstract}



\section{Introduction}

Nariman proved that every monomial in the Euler class and the
Pontryagin classes $p_1,\ldots,p_{n-1}$ remains nonzero in the rational
cohomology of the discrete orientation-preserving diffeomorphism group
of $S^{2n-1}$ \cite[Theorem~1.2]{Nariman}. He asked whether the comparison
is injective on the entire polynomial algebra, also for the identity
component \cite[Remarks~1.3 and 3.4]{Nariman}. Prigge established
injectivity for $S^3$ by using a family of weighted circle subgroups
of the coordinate torus \cite[Theorem~1.4 and Corollary~1.6]{Prigge3}.
Prigge also raised the real-coefficient injectivity question for the
discrete group \cite[p.~3, end of \S1]{PriggeGF}. We use the numbering
of the first arXiv version of \cite{PriggeGF}.

\begin{mainresult}\label{thm:sphere}
Let $n\geq2$, and let $G$ be either $\Diff_0(S^{2n-1})$ or
$\Diff_+(S^{2n-1})$ with its smooth topology. The comparison map
$BG^\delta\to BG$ induces an injection
\[
  \QQ[e,p_1,\ldots,p_{n-1}]
  \longrightarrow H^*(BG^\delta;\QQ).
\]
Here $G^\delta$ has the discrete topology, and $e,p_i$ are the
characteristic classes of the universal sphere bundle as in
\cite[Section~1]{Nariman}. The corresponding statement with
real coefficients also holds.
\end{mainresult}

For $S^3$, Theorem~\ref{thm:sphere} recovers the existence of flat
sphere bundles with nonzero Euler number, the existence part of Ghys's
question in Langevin's 1992 list \cite[Question~F.1.1]{Langevin}.

In sphere dimensions $2n-1\geq5$, Galatius and Randal-Williams proved
algebraic independence of $e^2,p_1,p_2,\ldots$ in the rationalized
integral cohomology $H^*(B\Diff^\delta(S^{2n-1});\mathbb Z)\otimes\QQ$
\cite[Theorem~1.7]{GRW}. The natural map from rationalized integral
cohomology to rational singular cohomology can lose information
\cite[Remark~1.5]{Nariman}. Theorem~\ref{thm:sphere} concerns rational
singular cohomology directly. The linear sphere bundles used here
restrict $p_n-e^2$ and $p_{n+j}$ for $j>0$ to zero.

The companion paper \cite{KuosaHomology} uses the same
Mather--Thurston model to study the comparison map on second and third
integral homology for closed connected oriented fibers.

A locally free circle action has a nowhere-zero infinitesimal
generator. For each principal circle bundle, a foliation on the
associated manifold bundle gives a normal bundle which becomes the
vertical tangent bundle upon adding a trivial line. This supplies
Haefliger lifts even when some circle stabilizers are finite and
nontrivial. A torus action with no common fixed point has an open
cone of infinitesimal generators with this property. Integral
directions in that cone detect the polynomial ring of the torus.

For the converse, a common fixed point allows evaluation in the
Haefliger classifying space. The resulting normal bundle is induced
by the tangent representation at that point. Bott vanishing then
forces its Pontryagin classes to be nilpotent. Their elementary
symmetric polynomial expressions determine the radical of the
kernel of the Borel pullback.

Theorem~\ref{thm:sphere} concerns discrete group cohomology.
In Section~\ref{sec:gf} we use maps of nonzero degree to transfer the Hopf
circle test to weighted actions in Haefliger's section model. We then
compute on cochains how the Chern--Weil classes restrict to the
relative Gelfand--Fuks cohomology for these circles.

\section{The Borel model and circle bundles}

Let $M$ be a closed connected oriented smooth $d$-manifold with
$d\geq2$. Write $\Gamma_d^+$ for the groupoid of germs of
orientation-preserving smooth local diffeomorphisms of $\RR^d$ and
\[
 \nu_d:B\Gamma_d^+\longrightarrow B\GL_d^+(\RR)
\]
for the universal normal bundle map. Let $\gamma_d$ be the
universal oriented $d$-plane bundle over the target. We use the
space $\TT=\Bun(TM,\nu_d^*\gamma_d)$ of fiberwise oriented linear
isomorphisms covering maps $M\to B\Gamma_d^+$, with the compact-open
topology on bundle maps. The point foliation
on $M$ provides a point of $\TT$. The left action of $\Diff_+(M)$
is $g\cdot u=u\circ Dg^{-1}$. Since $TM$ is locally compact Hausdorff,
evaluation is continuous and so is the action by adjunction.
Write $\TT//H=EH\times_H\TT$ for a
group $H$ acting through a homomorphism to $\Diff_+(M)$, and
$p_H:\TT//H\to BH$ for the projection.

Since $M$ is closed, all its diffeomorphisms have compact support.
For $G=\Diff_+(M)$, the equivariant Mather--Thurston theorem gives
a factorization up to homotopy
\begin{equation}\label{eq:mt}
 BG^\delta\xrightarrow{\ \beta\ }\TT//G\xrightarrow{\ p_G\ }BG
\end{equation}
of the comparison $\eta_G$, with $\beta$ having acyclic homotopy
fibers \cite[Theorem~2.2 and Corollary~2.4]{Nariman}.
Choose the homotopy $p_G\beta\simeq\eta_G$ given by this factorization
and compose it with $BG\to B\pi_0G$. Taking homotopy fibers
over the basepoint of $B\pi_0G$ gives the factorization for
$G_0=\Diff_0(M)$. On the discrete side the fiber is
$B(G_0^\delta)$, since $G_0^\delta$ is the kernel of the component
homomorphism. Since $G$ is locally contractible, $G_0$ is open.
The extension $G_0\to G\to\pi_0G$ gives the
other two fibers $\TT//G_0$ and $BG_0$, with the induced
comparison $\eta_{G_0}$ and projection $p_{G_0}$.
The map on these fibers is a homotopy pullback of $\beta$,
so it is also acyclic. In particular, $\beta^*$ in each
factorization is an isomorphism on ordinary cohomology.
For either choice $G=\Diff_+(M)$ or $\Diff_0(M)$ and any
continuous homomorphism $\rho:H\to G$, the map of
Borel spaces commutes with the projections over $B\rho$. Thus
\begin{equation}\label{eq:restriction}
 \eta_G^*c=0 \quad\Longrightarrow\quad
 p_H^*(B\rho)^*c=0.
\end{equation}

\begin{lemma}\label{lem:circle}
Suppose $S^1$ acts smoothly on $M$ with nowhere-zero infinitesimal
generator. For every smooth principal $S^1$-bundle $P\to B$ over a
smooth manifold, the classifying map $B\to BS^1$ lifts up to homotopy
through $p_{S^1}$.
\end{lemma}

\begin{proof}
Let $X$ denote the infinitesimal generator on $M$, let $Z$ be the
generator on $P$, and let $\pi:E=P\times_{S^1}M\to B$ be the
associated bundle. On $P\times M$ the involutive distribution
$TP\oplus\RR X$ is invariant under the action
$(p,m)\mapsto(pt,t^{-1}m)$ and contains the kernel of the quotient
submersion, which is spanned by $(Z,-X)$. It descends to an
involutive distribution on $E$. In a local trivialization it is
$TU\oplus\RR X$ on $U\times M$. For a change of trivialization
$(b,m)\mapsto(b,g(b)m)$, the derivative in the base directions
adds a multiple of $X$, and the derivative in the fiber preserves
$\RR X$. This also verifies the gluing directly. The resulting
foliation $\mathcal{F}$ has codimension $d-1$.

The image $\bar X$ of $(0,X)$ on $E$ is a nowhere-zero vertical
field. The inclusion of the vertical tangent bundle into $TE$
gives an isomorphism
\[
       T_\pi E/\RR\bar X\cong TE/T\mathcal{F}.
\]
Indeed the vertical tangent bundle meets the foliation tangent
bundle in $\RR\bar X$, and together they span $TE$.
Orient $TE/T\mathcal{F}$ by placing $\bar X$ first in a positive
vertical frame. A metric gives an oriented isomorphism
$T_\pi E\cong \eps^1\oplus (TE/T\mathcal{F})$.
Choose oriented local transverse maps $f_i$ of $\mathcal{F}$.
At each overlap point $x$, a local transverse change $\psi$
represents the transition germ at $f_j(x)$ and satisfies
$f_i=\psi\circ f_j$ near $x$. Replace the transverse maps by
$(0,f_i)$ and the transition germ by the germ of
$\mathrm{id}_{\RR}\times\psi$ at $(0,f_j(x))$. This operation
preserves identities and composition. It is continuous in the
germ topology, since a local section of germs of $\psi$ on
$U\subset\RR^{d-1}$ is sent into the local section of
$\mathrm{id}_{\RR}\times\psi$ on $\RR\times U$ along $y\mapsto(0,y)$.
The derivative cocycle is the direct sum of the identity on the
new line and the original normal cocycle. This gives an oriented
$\Gamma_d^+$-structure with normal bundle $T_\pi E$.

The cocycle is numerable since the manifold $E$ is paracompact.
Choose a classifying bundle map
$\Phi:T_\pi E\to \nu_d^*\gamma_d$. For $p\in P$ write
$\phi_p:M\to E_{\pi_P(p)}$ for $m\mapsto[p,m]$, where
$\pi_P:P\to B$ is the principal bundle projection. Then
$D\phi_p$ preserves the fiber orientation and
$h(p)=\Phi\circ D\phi_p$ depends continuously on $p$ in the
compact-open topology by adjunction, since $TM$ is locally compact.
If $t\in S^1$, then
$\phi_{pt}=\phi_p\circ\rho(t)$, so $h(pt)=t^{-1}\cdot h(p)$.
Thus $h$ gives a section of $P\times_{S^1}\TT$, the pullback
of the Borel fibration along the classifying map of $P$.
\end{proof}

We apply Lemma~\ref{lem:circle} to the Hopf bundles
$S^{2a+1}\to\CP^a$. Its construction stabilizes the transverse
structure of the orbit foliation. For a description of the Borel
construction via transversals, see \cite[Theorem~4.1]{Carchedi}.

A finite-base lift need not come from a fixed point of $\TT$.
For the circle action with weights $(1,1,2)$ on $S^5$, the element
$-1$ fixes each point on the third coordinate axis but acts
nontrivially on its tangent space. An invariant bundle map would
identify this tangent action with the identity, which is impossible
for a fiberwise isomorphism.

\section{A torus criterion and the radical of the kernel}\label{sec:torus}

\paragraph{Detection on circle subgroups.}
Let $Y$ be a $T$-space, with $T$ a compact torus, and take
coefficients in $\QQ$ or $\RR$. Suppose the pullback along
$Y//S^1\to BS^1$ is injective for every homomorphism
$\lambda:S^1\to T$ represented by a lattice point in some
nonempty open cone in $\operatorname{Lie}(T)$. Here $S^1$ acts
through $\lambda$.
Then the pullback along $Y//T\to BT$ is injective. Indeed, identify
$H^*(BT)$ with the symmetric algebra on the character space in
degree two. If a homogeneous polynomial $Q$ of degree $2a$
vanishes in $H^*(Y//T)$, its restriction to $BS^1$ is
$Q(\lambda)x^a$, with $x$ the degree-two generator. Naturality
and circle injectivity imply $Q(\lambda)=0$. By homogeneity this
holds at all rational points of the cone, and hence on the open
cone by density. A polynomial with this property is zero.

Let $T$ be a compact torus acting smoothly on $M$. Write $M^T$
for the common fixed-point set, $K$ for the identity component
of the kernel of the action. For $\mathbf{k}=\QQ$ or $\RR$ let
$R=H^*(BT;\mathbf{k})$ and $I_T=\ker(p_T^*:R\to H^*(\TT//T;\mathbf{k}))$.

\begin{mainresult}\label{thm:torus}
With the above hypotheses,
\[
 I_T=0\quad\text{if } M^T=\varnothing,\qquad
 \sqrt{I_T}=\ker\bigl(R\to H^*(BK;\mathbf{k})\bigr)
 \quad\text{if } M^T\ne\varnothing.
\]
In particular, for a nontrivial action the Borel pullback is
injective exactly when $M^T=\varnothing$. For a trivial action
the Borel projection has a section.
\end{mainresult}

\begin{proof}[Proof when $M^T=\varnothing$]
Choose $Y$ in the Lie algebra $\mathfrak t$ of $T$ whose
one-parameter subgroup is dense. If the vector field $Y_M$
vanished at a point $m$, the flow of $Y_M$ would fix $m$, and
the closed stabilizer of $m$ would contain $T$. Thus $Y_M$ is
nowhere zero. Compactness of $M$ makes this condition open in
$\mathfrak t$. It is also invariant under positive rescaling.
The resulting nonempty open cone contains a dense set of
rational lattice directions. Each integral lattice element in
this cone defines a homomorphism $\lambda:S^1\to T$ whose
action has nowhere-zero generator.

For each such $\lambda$, Lemma~\ref{lem:circle} gives a map
$\CP^a\to\TT//S^1$ over the Hopf bundle classifying map, for
every $a$. The class $x^a$ pulls back to a generator on $\CP^a$,
so $H^*(BS^1)\to H^*(\TT//S^1)$ is injective. Applying the
preceding detection argument with $Y=\TT$ gives $I_T=0$.
\end{proof}

\begin{proof}[Proof when $M^T\ne\varnothing$]
Choose $m\in M^T$ and let $V=T_mM$ with its tangent
representation of $T$. The base map of $u\in\TT$ can be
evaluated at $m$. That value is invariant under the $T$-action,
so evaluation induces $f:\TT//T\to B\Gamma_d^+$.
For $v\in V$ we have $(t\cdot u)_m(D_m\rho(t)v)=u_m(v)$.
The resulting equivariant fiberwise isomorphism descends to
\begin{equation}\label{eq:eval}
       f^*\nu_d^*\gamma_d\cong p_T^*(ET\times_T V).
\end{equation}

Bott's vanishing theorem gives $\nu_d^*P=0$ for every real
Pontryagin monomial $P$ of degree greater than $2d$, by restricting
the universal vanishing on $B\Gamma_d$
\cite[Theorem~28.2]{MostowPerchik}. To see the universal statement
from the foliation theorem \cite{Bott}, use Thom realization
\cite{Thom} to test on maps $N\to B\Gamma_d^+$ from closed oriented
smooth manifolds. The pulled-back Haefliger structure is represented
by a foliation near the zero section of its normal bundle, transverse
to the fibers \cite{Haefliger}. The normal of this foliation restricts
to the given normal bundle on the zero section. Thus every such
evaluation vanishes. Change of coefficients from $\QQ$ to $\RR$ is
injective in cohomology, by the universal coefficient theorem, so
the vanishing also holds over $\QQ$.
By \eqref{eq:eval}, each $p_i(ET\times_T V)$ is nilpotent modulo
$I_T$.

Average a Riemannian metric on $M$ over $T$. With the induced
invariant inner product, the representation $V$ splits
as a trivial summand and real rotation planes with character
classes $\alpha_1,\ldots,\alpha_\ell\in H^2(BT;\mathbf{k})$.
The elementary symmetric polynomials in the $\alpha_j^2$
are the Pontryagin classes of $ET\times_T V$. In the reduced
ring $R/\sqrt{I_T}$ we therefore have
\[
             \prod_{j=1}^{\ell}(z-\alpha_j^2)=z^\ell.
\]
Substitution of $z=\alpha_j^2$ shows that each $\alpha_j$ is
zero in this quotient. The kernel of the tangent
representation equals the kernel of the action. Indeed,
an isometry of a connected Riemannian manifold that fixes a
point with identity derivative is the identity, by the
exponential map and continuation along geodesics. It follows
that $\operatorname{Lie}(K)$ is the intersection of the kernels
of the differentials of the rotation characters. The $\alpha_j$
therefore span its annihilator in the character space over $\mathbf{k}$.
Consequently the ideal they
generate in $R$ is $\ker(R\to H^*(BK;\mathbf{k}))$, and this ideal
is contained in $\sqrt{I_T}$.

For the other inclusion, $K$ acts trivially on $\TT$.
A point of $\TT$ gives a map $BK\to\TT//T$ over $BK\to BT$.
This implies $I_T\subset\ker(R\to H^*(BK;\mathbf{k}))$. The latter
ideal is radical because $H^*(BK;\mathbf{k})$ is a polynomial ring.
This proves the formula. When the action is nontrivial,
$K$ is a proper subtorus and its annihilator contains nonzero
classes. When the action is trivial, a choice of point in
$\TT$ gives a section of $p_T$.
\end{proof}

\begin{remark}
A circle has finite stabilizers everywhere precisely when its
action has no fixed points. Higher-dimensional tori can have
positive-dimensional stabilizers at individual points and still
satisfy $M^T=\varnothing$. The radical in
Theorem~\ref{thm:torus} describes the polynomial classes from
$BT$ whose images in the Borel model are nilpotent. The
implication \eqref{eq:restriction} need not reverse. Consider
$\rho:S^1\to\Diff_+(S^3)$ with $\rho(t)(z_1,z_2)=(tz_1,z_2)$.
The tangent representation at a fixed point is a weight-one
plane and a trivial line. By \eqref{eq:eval} and Bott vanishing,
$p_{S^1}^*(x^4)=0$, where $x$ generates $H^2(BS^1;\QQ)$.
For the sphere-bundle class $c=p_1^2$, the linear bundle gives
$(B\rho)^*c=x^4$ and hence $p_{S^1}^*(B\rho)^*c=0$.
However, $\eta_G^*c\ne0$ for $G=\Diff_+(S^3)$
\cite[Theorem~1.2]{Nariman}. For a related use of
Bott vanishing on vertical tangent bundles of even-sphere bundles,
see \cite[Theorem~1.6 and Section~4]{Nariman}.
\end{remark}

\section{The characteristic classes of odd sphere bundles}\label{sec:sphere}

\begin{proof}[Proof of Theorem~\ref{thm:sphere}]
Define the classes on $BG$ by coning the universal sphere bundle
fiberwise and taking the Euler and rational topological Pontryagin
classes of the resulting oriented Euclidean bundle
\cite[Section~1]{Nariman}. On a linear sphere bundle these agree with
the corresponding vector bundle classes \cite[Section~1]{Prigge3}.
The coordinate torus $T^n$
acts smoothly on $S^{2n-1}\subset\CC^n$ by independent rotations
of the coordinates. It lies in $\Diff_0(S^{2n-1})$. Since each
point has some nonzero coordinate, $(S^{2n-1})^{T^n}=\varnothing$.
Theorem~\ref{thm:torus} and \eqref{eq:restriction} imply that
a class vanishing on $BG^\delta$ must restrict to zero on $BT^n$.

On $BT^n$, write $x_j$ for the first Chern class of the $j$-th
coordinate line. Then the restrictions are
\[
  e=x_1\cdots x_n,\qquad
  p_i=\sigma_i(x_1^2,\ldots,x_n^2),
\]
where $\sigma_i$ denotes the $i$-th elementary symmetric
polynomial. Suppose a polynomial in the indicated $e,p_i$
restricts to zero. Write it as $Q_0(e^2,p)+eQ_1(e^2,p)$
and change $x_1$ to $-x_1$. Taking the sum and difference
gives zero for each summand separately. For the second
summand, cancel $x_1\cdots x_n$ in the polynomial ring.
As $e^2=\sigma_n(x_1^2,\ldots,x_n^2)$ on $BT^n$, the
algebraic independence of the $n$ elementary symmetric
polynomials implies $Q_0=Q_1=0$. This proves the claimed
injection. The same proof works over $\RR$. Alternatively, the
universal coefficient theorem embeds $H^*(X;\QQ)\otimes_{\QQ}\RR$
in $H^*(X;\RR)$ for any $X$, by evaluation on homology.
\end{proof}

\paragraph{Example.}
For $S^5$, the two degree-eight monomials $p_1^2,p_2$ are
detected using the circles with weights $(1,1,1)$ and $(1,1,2)$.
On $\CP^4$ the restrictions of $(p_1^2,p_2)$ from the corresponding
associated sphere bundles have coefficient rows $(9,3)$ and $(36,9)$
against $x^4$. Their determinant is $-27$. The second
circle has a nontrivial finite stabilizer on the third
coordinate axis. Since the matrix is nonsingular, no nonzero
linear combination of these two classes vanishes in
$H^8(BG^\delta;\QQ)$.

\paragraph{Relation to the free-action arguments.}
Nariman used a free torus action to construct an actual fixed
point of $\TT$ \cite[proof of Theorem~1.8]{Nariman}. Prigge
attributes the detection method to Allday and Puppe
\cite[Example~3.1.16]{AP} and uses it for the circles of weights
$(m,m+2)$, with $m$ positive and odd. These circles have stabilizers
of orders $m$ and $m+2$ on the two coordinate axes. Their Borel
injections follow from an equivariant map out of the free diagonal
action, the rational comparison of bundle-map spaces, the equivariant
triviality of the pulled-back tangent bundle and a fixed point for the
free action on the resulting bundle-map space
\cite[Propositions~2.1 and~2.6, Lemmas~2.2 and~2.4]{Prigge3}.
The foliation on the associated bundle in Lemma~\ref{lem:circle}
gives circle tests for every locally free circle action.

\clearpage
\section{Relative Gelfand--Fuks cohomology}\label{sec:gf}

Let $d=2n-1$, $n\ge2$, $G=\mathrm{SO}(d+1)$ and let
$\mathcal L_{S^d}$ be the Lie algebra of smooth vector fields.
Prigge proved injectivity for $d=3$ and expected it for all odd $d$
\cite[Theorem~2.20 and Remark~2.22]{PriggeGF}.

\begin{mainresult}\label{thm:gf}
For $\mathbf{k}=\QQ$ or $\RR$ the projection
$p:\mathcal S_d//G\to BG$ in the section model below induces an
injection on cohomology over $\mathbf{k}$. Moreover, the
Chern--Weil map of \cite[(1.1)]{PriggeGF}
\[
 H^*(BG;\RR)\longrightarrow
 H^*_{\mathrm{GF}}(\mathcal{L}_{S^d};G)
\]
is injective.
\end{mainresult}

Write $F_d$ for the restriction of the universal $\mathrm{U}(d)$
principal bundle to the Schubert $2d$-skeleton of $B\mathrm{U}(d)$.
The first omitted Schubert cells have dimension $2d+2$, so $F_d$
is $2d$-connected. Let $E_d\to S^d$ be the bundle with fiber
$F_d$ associated to the oriented orthonormal frame bundle of
$TS^d$ via $g\cdot y=yg^{-1}$ for $g\in\mathrm{SO}(d)\subset\mathrm U(d)$.
Then $\mathcal S_d=\operatorname{Sect}(E_d)$ carries the induced
rotation action.

\begin{proof}[Proof of Theorem~\ref{thm:gf}, Borel assertion]
Fix a vector $w$ of positive integer weights. Give the source
sphere the free diagonal circle action and the target sphere the
weighted action $t\cdot z=(t^{w_1}z_1,\ldots,t^{w_n}z_n)$.
The map
\begin{equation}\label{eq:weighted}
 f_w(z)=\frac{(z_1^{w_1},\ldots,z_n^{w_n})}
              {\lVert(z_1^{w_1},\ldots,z_n^{w_n})\rVert}
\end{equation}
is equivariant, as in Prigge's construction for $S^3$
\cite[Lemma~2.2]{Prigge3}. Its degree is $\prod_jw_j$, the
local degree at zero of the complex coordinate power map. A small
regular value with all coordinates nonzero has $\prod_jw_j$
preimages near zero, each with positive local degree.

Since the source action is free, $f_w^*E_d$ descends to an
$F_d$-bundle on the Hopf quotient $\CP^{n-1}$. This bundle has a
section by obstruction theory, since $F_d$ is $2d$-connected and
$\dim_{\RR}\CP^{n-1}=d-1$. Its pullback is a circle-fixed point
in $\mathcal S'_w=\operatorname{Sect}(f_w^*E_d)$. Consequently
$\mathcal S'_w//S^1\to BS^1$ has a section.

Pullback along $f_w$ gives an equivariant map
$\mathcal{S}_d\to\mathcal{S}'_w$. We check it is a rational
equivalence. The complexified tangent bundle of $S^d$ is
stably trivial by the standard embedding in $\RR^{d+1}$.
It is trivial in rank $d$, since stabilization is injective
on the clutching group $\pi_{d-1}(\mathrm{U}(d))$ by the
fibration with quotient $S^{2d+1}$. A unitary trivialization
of this bundle and its pullback identify the section-space map,
after forgetting the circle actions, with precomposition by
$f_w$ on $\operatorname{Map}(S^d,F_d)$.

Evaluation at $(1,0,\ldots,0)$ gives a fibration over $F_d$ with
fiber $\Omega^d F_d$, split by constant maps. Since $f_w$ fixes this
point, precomposition acts as the identity on the base and as
multiplication by $\deg(f_w)$ on the homotopy groups of the fiber
by suspension and adjunction. The mapping spaces are simply connected
by the connectivity of $F_d$. The long exact sequences give isomorphisms
on rational homotopy groups. The rational Whitehead theorem and
universal coefficients give isomorphisms on rational and real cohomology.
Comparing the Serre spectral sequences over $BS^1$ yields the same
cohomology isomorphisms for $\mathcal{S}_d//S^1\to\mathcal{S}'_w//S^1$.
As the latter space projects to $BS^1$ with a section,
$H^*(BS^1)\to H^*(\mathcal{S}_d//S^1)$ is injective for the weighted action.

The positive weights form the lattice points of the positive
orthant of the coordinate torus. The detection argument of
Section~\ref{sec:torus} applied to $Y=\mathcal{S}_d$ now gives injectivity
over $BT^n$. The restriction from $BG$ to $BT^n$ is injective by the maximal
torus theorem, or by transfer since $\chi(G/T^n)$ is the order of
the Weyl group. Naturality proves the claim.
\end{proof}

\clearpage
\begin{proof}[Proof of Theorem~\ref{thm:gf}, Chern--Weil assertion]
Put $\mathcal L=\mathcal L_{S^d}$ and $\mathfrak g=\mathfrak{so}(d+1)$.
For the usual bracket embed $\mathfrak g$ by $j(\xi)(x)=-\xi x$.
For the round metric, $L^2$ projection onto $j(\mathfrak g)$ followed by
$j^{-1}$ gives a continuous $G$-equivariant one-cochain
$\theta:\mathcal L\to\mathfrak g$ with $\theta j=\mathrm{id}$.
We use $d\theta(Y,Z)=-\theta([Y,Z])$ and
$F_\theta=d\theta+\tfrac12[\theta,\theta]$.

For each primitive positive weight vector let $K\subset G$ be its circle
and $q:\mathcal S_d//K\to BK$ the projection. Evaluation shows that
$\mathcal S_d$ is $d$-connected. By the Serre spectral sequence
$q^*u$ spans $H^2(\mathcal S_d//K;\RR)$ for $0\ne u\in H^2(BK;\RR)$.
Its powers survive by the weighted circle test. For this effective
action we use only Haefliger's graded ring isomorphism
$H^*_{\mathrm{GF}}(\mathcal L;K)\cong H^*(\mathcal S_d//K;\RR)$
\cite[Theorem~$1'$]{HaeGF} (see also \cite[Theorem~2.2]{PriggeGF}).
Thus every nonzero degree-two class on the left maps to a nonzero
multiple of $q^*u$ and has all powers nonzero.

For $0\ne X\in\operatorname{Lie}(K)$ project $\theta$ onto
$\RR X$ using an invariant inner product on $\mathfrak g$.
Write the result as $X\alpha$. Then $\alpha$ is $K$-invariant and
$\alpha(jX)=1$, so $d\alpha$ is $K$-basic. If $d\alpha=d\beta$
for a $K$-basic one-cochain $\beta$, then $\alpha-\beta$ vanishes
on brackets, hence on $j(\mathfrak g)$ since $\mathfrak g$ is perfect.
This contradicts $(\alpha-\beta)(jX)=1$. Thus $[d\alpha]^m\ne0$
for all $m\ge1$.

Let $Q$ be a homogeneous $G$-invariant polynomial of degree $m\ge1$
on $\mathfrak g$. The forms $\theta_s=(1-s)\theta+sX\alpha$ are $K$-equivariant
and take $jX$ to $X$. Thus $\dot\theta_s$ and $F_s=F_{\theta_s}$
are horizontal for $K$. By invariance of $Q$ the transgression
$m\int_0^1 Q(\dot\theta_s,F_s,\ldots,F_s)\,ds$ is $K$-basic,
where we use the polarization of $Q$. Its differential is
$Q(F_1)-Q(F_0)$. The same argument between any two $G$-connections
gives a $G$-basic transgression, so the map in \cite[(1.1)]{PriggeGF}
is independent of $\theta$.

Since $F_1=X\,d\alpha$, the inclusion of $G$-basic into $K$-basic
cochains sends $[Q(F_0)]$ to $Q(X)[d\alpha]^m$ in cohomology.
If $[Q(F_0)]=0$ in $G$-basic cohomology, $Q$ vanishes on all
these lines, hence on all
positive integral weights. Polynomial detection and conjugacy then
give $Q=0$ on $\mathfrak g$.
\end{proof}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{0pt}

\bibitem{AP}
C.~Allday and V.~Puppe, \emph{Cohomological Methods in
Transformation Groups}, Cambridge Studies in Advanced Mathematics
\textbf{32}, Cambridge University Press, Cambridge, 1993.

\bibitem{Bott}
R.~Bott, \emph{On a topological obstruction to integrability},
in Global Analysis, Proc. Sympos. Pure Math. \textbf{16},
Amer. Math. Soc., Providence, RI, 1970, 127--131.

\bibitem{Carchedi}
D.~Carchedi, \emph{On the homotopy type of higher orbifolds and
Haefliger classifying spaces}, Adv. Math. \textbf{294} (2016), 756--818.
\href{https://arxiv.org/abs/1504.02394}{arXiv:1504.02394}.

\bibitem{GRW}
S.~Galatius and O.~Randal-Williams, \emph{Algebraic independence of
topological Pontryagin classes}, J. Reine Angew. Math. \textbf{802}
(2023), 287--305.
\href{https://doi.org/10.1515/crelle-2023-0051}{doi:10.1515/crelle-2023-0051}.

\bibitem{Haefliger}
A.~Haefliger, \emph{Homotopy and integrability}, in Manifolds---Amsterdam
1970, Lecture Notes in Math. \textbf{197}, Springer, Berlin, 1971, 133--163.

\bibitem{HaeGF}
A.~Haefliger, \emph{On the Gelfand--Fuks cohomology},
Enseign. Math. (2) \textbf{24} (1978), 143--160.\newline
\href{https://doi.org/10.5169/seals-49696}{doi:10.5169/seals-49696}.

\bibitem{KuosaHomology}
N.~Kuosa, \emph{The second and third homology of discrete
diffeomorphism groups}, Hexagon preprint, 2026.
\href{https://hexagonmath.org/2612.06465v1}{hexagon:2612.06465v1}.

\bibitem{Langevin}
R.~Langevin, \emph{A list of questions about foliations},
in Differential Topology, Foliations, and Group Actions (Rio de Janeiro, 1992),
Contemp. Math. \textbf{161}, Amer. Math. Soc., 1994, 59--80.
\href{https://www.foliations.org/surveys/FoliationProblems1992.pdf\#page=8}{Problem list}.

\bibitem{MostowPerchik}
M.~Mostow and J.~Perchik, \emph{Notes on Gel'fand--Fuks cohomology and
characteristic classes}, notes on lectures by R.~Bott at the 1973
Eleventh Holiday Symposium, New Mexico State University, 1975.
Reprinted in \emph{Raoul Bott: Collected Papers}, Vol.~3,
\emph{Foliations}, Birkh\"auser, Boston, 1995.
\href{https://people.math.harvard.edu/~dafr/M392C-2012/Readings/BottNotes.pdf#page=57}{Theorem~28.2, p.~341 in the linked copy}.

\bibitem{Nariman}
S.~Nariman, \emph{On invariants of foliated sphere bundles},
Comment. Math. Helv. \textbf{101} (2026), 667--683.
\href{https://doi.org/10.4171/CMH/607}{doi:10.4171/CMH/607}.

\bibitem{Prigge3}
N.~Prigge, \emph{A note on invariants of foliated $3$-sphere bundles},
\href{https://arxiv.org/abs/2409.06408}{arXiv:2409.06408}, 2024.

\bibitem{PriggeGF}
N.~Prigge, \emph{A note on relative Gelfand--Fuks cohomology of
spheres}, Bull. Lond. Math. Soc. \textbf{58} (2026), no.~5, e70357.
\href{https://doi.org/10.1112/blms.70357}{doi:10.1112/blms.70357},
\href{https://arxiv.org/abs/2503.07322}{arXiv:2503.07322}.

\bibitem{Thom}
R.~Thom, \emph{Quelques propri\'et\'es globales des vari\'et\'es
diff\'erentiables}, Comment. Math. Helv. \textbf{28} (1954), 17--86.
\href{https://doi.org/10.1007/BF02566923}{doi:10.1007/BF02566923}.

\end{thebibliography}
\end{document}